\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=26mm,bottom=26mm,headheight=14pt,headsep=12pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,booktabs,microtype,xcolor,fancyhdr}
\usepackage[scaled=.90]{helvet}

\usepackage{hyperref}
\definecolor{navy}{HTML}{182E42}
\definecolor{sea}{HTML}{00645D}
\hypersetup{colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea,
 pdftitle={A binary counterexample to the relaxed class P question},pdfauthor={Eli Katz},
 pdfsubject={Combinatorics on words, palindromic primitive morphic words}}
\newcommand{\Lang}{\mathcal L}
\newcommand{\rev}[1]{\widetilde{#1}}
\newcommand{\bits}[1]{\mathtt{#1}}
\newcommand{\D}{\Delta}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\title{\color{navy}\bfseries A binary counterexample to the\\ relaxed class P question}
\author{Eli Katz}
\date{24 December 2026}
\DeclareMathSizes{8.5}{9}{7}{5}
\begin{document}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{4pt}
\setlength{\belowdisplayshortskip}{4pt}
\vspace*{-14mm}
{\let\newpage\relax\maketitle}
\thispagestyle{plain}
\vspace{-10pt}
\begin{abstract}
We construct a binary word with arbitrarily long palindromic prefixes by coding a primitive fixed point on three letters. Its factor language cannot be contained in that of any morphic image of a primitive fixed point when both the substitution and the output morphism are conjugate to class P maps. Harju, Vesti and Zamboni introduced a relaxation of the Hof--Knill--Simon question. Our example gives a negative answer to the primitive formulation left open by Graham. The proof compares overlapping counts of a word and its reversal. The main theorem has been checked in Lean 4.
\end{abstract}

\section{The question and the example}
For a right-infinite word $w$, let $\Lang(w)$ be its finite contiguous factors. Call $w$ palindromic if it contains arbitrarily long palindromes. A substitution is primitive if some common positive power sends every letter to a word containing every letter.

Graham \cite{graham} gave a five-letter counterexample to the same-alphabet question of Hof, Knill and Simon \cite{hks}. The two-map formulation goes back to Harju, Vesti and Zamboni \cite{hvz}. Labb\'e and Pelantov\'a \cite{lp} compare factor languages in their Version~3. We address the following primitive formulation left open by Graham \cite[p.~2]{graham}.

If $x$ is a morphic image of a primitive fixed point and $x$ is palindromic, must $\Lang(x)=\Lang(\psi(v))$ for some $v=\varphi(v)$, with $\varphi$ primitive and both $\varphi,\psi$ conjugate to class P maps? We call such a $\psi(v)$ a \emph{presentation} and allow any finite auxiliary alphabet. Section~2 gives the conventions.

\begin{theorem}\label{thm}
Let $h$ and the coding $\pi$ be given by
\[
\begin{array}{c c c c}
\toprule
 i&h(i)&\pi(i)&\pi h(i)\\ \midrule
 a&\bits{abaaca}&0&\bits{010010}\\
 b&\bits{ababba}&1&\bits{010110}\\
 c&\bits{accaca}&1&\bits{011010}\\
\bottomrule
\end{array}
\]
Then $h$ is primitive, and $x=\pi(h^\infty(a))$ has arbitrarily long palindromic prefixes. For every presentation $y$ with output alphabet $\{0,1\}$ and any finite source alphabet, $\Lang(x)\not\subseteq\Lang(y)$. In particular, equality of the two languages is impossible.
\end{theorem}

Tan's binary theorem \cite[Theorem~4.1]{tan} concerns a generator on two letters. Here the coding turns three letters into two. We distinguish the languages by counting $\bits{1011}$ and its reversal $\bits{1101}$.

\newpage
\section{A bound for complete images}
The first step controls the entire image of a letter after any number of iterations. The key point is that a conjugating word can be arbitrarily long. Its contribution will cancel out of the estimate.

All alphabets are finite. A morphism acts by concatenation. A class P morphism $f$ has $f(i)=p q_i$ with a common palindrome $p$ and palindromes $q_i$, possibly empty. We allow a larger class by imposing this rule only for nonempty images. A conjugacy step between $f$ and $g$ means that for one finite word $t$,
\[
                     f(i)t=tg(i)\quad\text{for every letter }i,
\]
or the same with $f,g$ interchanged. We allow each of the two maps in a presentation to be connected to the class by a finite chain of such steps. This includes the common suffix convention, since the suffix can be moved to the front. We require the output word to be infinite.

Let $\rev U$ denote reversal. Set
\[
       \D(U)=\#_{\bits{1011}}(U)-\#_{\bits{1101}}(U),
\]
counting overlapping occurrences. Then $\D(\rev U)=-\D(U)$. At most three starting positions cross a cut between two words, so
\begin{equation}\label{cut}
         |\D(UV)-\D(U)-\D(V)|\le 3.
\end{equation}

\begin{lemma}\label{whole}
For every presentation $y=\psi(v)$ with $v=\varphi(v)$, every source letter $i$ and every $d\ge0$,
\[
                     |\D(\psi\varphi^d(i))|\le3 .
\]
\end{lemma}
\begin{proof}
Write $U\sim V$ when $Ut=tV$ for some finite word $t$. This is equivalence up to cyclic rotation. Indeed, for $U$ nonempty cancel whole copies of $U$ from the front of $t$ until the remainder $R$ has length less than $|U|$. Then $UR=RV$ forces $U=RS$ and $V=SR$ for some $S$. Conversely $R$ witnesses that rotation. If $U$ is empty then so is $V$. The relation is preserved by reversal and by morphisms.

For a class P map $f$, expansion of its letter images gives
\[
                  f(W)p=p\,\rev{f(\rev W)} .
\]
Erased letters can be dropped on both sides. If $W\sim\rev W$, it follows that
\[
                   f(W)\sim f(\rev W)\sim\rev{f(W)}.
\]
The second relation uses the displayed identity with $\rev W$ in place of $W$. A conjugacy equation on letters holds on every word, so the implication survives each conjugacy step.

Start with $i$, which is a palindrome. Applying the implication $d$ times to $\varphi$ and once to $\psi$ gives $T\sim\rev T$ for $T=\psi\varphi^d(i)$. Choose $t$ with $Tt=t\rev T$. Apply \eqref{cut} to both sides. The two appearances of $\D(t)$ cancel, giving $2|\D(T)|\le6$ regardless of the length of $t$.
\end{proof}

\newpage
\section{Passing to arbitrary factors}
\begin{lemma}\label{factors}
For a fixed presentation $y=\psi(v)$, every factor $w$ of length $N\ge1$ satisfies
\[
                   |\D(w)|=O_{\varphi,\psi}(\log(N+2)).
\]
\end{lemma}
\begin{proof}
On a one-letter alphabet we may replace the substitution by doubling, preserving the fixed word and its output. On a larger alphabet, primitivity gives a power whose images contain at least two distinct letters. In either case choose $r$ with $|\varphi^r(i)|\ge2$ for every $i$. Put $T_d(i)=\psi\varphi^d(i)$, $M=\max_i |\varphi(i)|$ and $Q=\max_i|\psi(i)|$.

Some letter survives $\psi$, since $y$ is infinite. A positive power $s$ witnessing primitivity therefore gives $|T_s(i)|\ge1$. By induction,
\[
                 |T_{rj+s}(i)|\ge 2^j\qquad(j\ge0).
\]
Indeed, one expands $\varphi^r(i)$ into at least two letters, then applies $T_{rj+s}$ to each. Thus at $d=r\lceil\log_2 N\rceil+s$ every block has length at least $N$.

At any depth $d$, every prefix or suffix of a single block $T_d(i)$ has absolute score at most $K_d=Q+6Md$. At depth zero use length. At the next depth, read from the chosen end. There are at most $M$ complete children and at most one partial child. A complete child costs at most three by Lemma~\ref{whole}, and each cut costs at most three by \eqref{cut}. This proves the bound inductively, even with empty children.

Since $v=\varphi^d(v)$, the blocks $T_d(i)$ tile $y$. A length-$N$ factor meets at most two consecutive blocks at the chosen depth. If it crosses their boundary it is a suffix followed by a prefix. If it lies in one block, compare the prefixes ending just before it and at its end. Either way \eqref{cut} gives $|\D(w)|\le2K_d+3$.
\end{proof}

\section{Proof of Theorem~\ref{thm}}
For each letter $i$, the word $h^2(i)$ contains all three letters. Also $h(a)$ starts in $a$. Write
\[
 A_n=\pi h^n(a),\qquad B_n=\pi h^n(b),\qquad C_n=\pi h^n(c).
\]
Reversing and interchanging $b,c$ commutes with $h$ by the table. The coding identifies $b,c$, so $A_n$ is a palindromic prefix of length $6^n$ and $C_n=\rev{B_n}$. Each $B_n$ occurs in $A_{n+1}$.

The first-level scores are $0,1,-1$. In particular $B_1=\bits{010110}$ contains $\bits{1011}$ starting at its second symbol and has no occurrence of $\bits{1101}$. At every positive level each block begins and ends in $0$. A window crossing a boundary contains $00$, which neither test word contains. Hence scores add exactly at these boundaries. Each $A_n$ has score zero by symmetry. The rule for $b$ now gives, by induction for $n\ge1$,
\[
 B_{n+1}=A_n B_n A_n B_n B_n A_n,\qquad
 \D(B_n)=3^{n-1},\qquad |B_n|=6^n .
\]
For instance, at length $6^6=46{,}656$, the score of $B_6$ is $243$ while $A_6$ has score zero. If a presentation contained all the $B_n$, Lemma~\ref{factors} would give $3^{n-1}=O(n)$. This is impossible. \hfill$\square$

\newpage
\linespread{1}\fontsize{9pt}{10.98pt}\selectfont\setlength{\parskip}{1.2pt}\setlength{\medskipamount}{4pt}\setlength{\smallskipamount}{2.5pt}\enlargethispage{4pt}
\section{Scope and verification}
\noindent\textbf{Scope.}\enspace%
The primitive requirement on the competing substitution follows Graham's formulation \cite[p.~2]{graham}. The display of Version~3 in Labb\'e and Pelantov\'a \cite[p.~3 of the preprint]{lp} does not explicitly require it. If arbitrary stationary words and identity maps are admitted, then every word is represented by taking both maps to be identities. Theorem~\ref{thm} addresses the primitive formulation.

Harju, Vesti and Zamboni \cite[Theorem~2]{hvz} give a positive result under finite palindromic defect. Consequently the example has infinite defect. Their Proposition~2.7 establishes closure of the usual conjugate class under composition. Ambro\v{z} et al. \cite[Proposition~9]{akmp} obtain a logarithmic bound for palindromic length in primitive class P fixed points. Comparing factor counts with reversal is central in the study of $k$-abelian palindromes \cite{ckp}. The six-bit word $\bits{010110}$ itself appears in Khaziev \cite[Section~3.2]{kh}. Here the recursive placement of blocks makes the signed excess grow while preserving palindromic prefixes.

\par\medskip\noindent\textbf{Formal verification.}\enspace%
The file \texttt{P13\_Theorem1.lean} is available from the author on request. It imports only \texttt{Std}. With Lean 4.19.0, run
\par\smallskip{\centering\texttt{lean -DwarningAsError=true P13\_Theorem1.lean}\par}\smallskip\noindent
The declaration \texttt{P13.theorem1\_strong} gives Theorem~\ref{thm}. The proof uses actual infinite words and finite contiguous factors. It suffices in Lean to use the one-sided bound $\D(w)\le2Q+12Md+30$ at depth $d=3r(n+1)+s$ for $B_{n+1}$. The source prints the statement and its axiom dependencies. The hand proof above is self-contained.

\par\medskip\fontsize{9.5pt}{11pt}\selectfont\noindent\textbf{Acknowledgements.}\enspace%
I dedicate this paper to the memory of Amos~J.~Wittenberg, my dear friend and study partner for many decades, who passed away peacefully today, 24~December 2026. Amos was a mathematical wizard. He taught me almost all the mathematics I know.

\par\smallskip\noindent Through his close study of the classical texts of Kabbalah, especially their use of gematria, Amos came to see a profound connection between the natural numbers and the structures hidden in the forms and names of Hebrew letters.

\par\smallskip\noindent In 2024 Amos proved that the complete Fibonacci sequence emerges from the three letters that spell Aleph through both traditional forms of recursive \emph{milui}, using the `filling with Aleph' convention \cite[\S 2]{wittenberg}.

\par\smallskip\noindent When each letter is expanded into its full name, Aleph and Lamed each yield the even-indexed Fibonacci numbers, whilst Peh yields the odd-indexed numbers. Interleaved, they give the complete Fibonacci sequence. When only the `hidden' letters that complete each name are retained, the same sequence emerges directly, one term at a time. Both remarkable identities hold \emph{ad infinitum}.

\par\smallskip\noindent Among the ancient linguistic and mystical traditions I have examined, Hebrew alone appears to possess both the letter names and the traditional methods of expansion that together reveal the complete Fibonacci sequence in both forms.

\par\smallskip\noindent Of the 22 Hebrew letters, exactly four exhibit these Fibonacci patterns from the outset. Heh, Aleph, Lamed and Peh together spell \emph{ha-Aleph}, `the Aleph'. Aleph, the first letter of the Hebrew alphabet, has the numerical value of one in gematria and, for me, evokes the One.

\par\smallskip\noindent It was Amos who initiated and guided the wider inquiry from which this paper grew.

\par\medskip\fontsize{9pt}{10.8pt}\selectfont\noindent\textbf{Provenance.}\enspace%
Eli Katz directed the investigation reported here. OpenAI models generated the construction, proofs, Lean formalisation and text, and assisted with the literature search and adversarial checks. Claude (Anthropic) independently checked the written proof and the example. This preprint has not been peer reviewed.

\begingroup
\fontsize{8.5pt}{10pt}\selectfont
\endgroup
\end{document}